\documentclass[11pt]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,60,104}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\HH}{\mathcal H}
\newcommand{\JJ}{\mathcal J}
\newcommand{\PP}{\operatorname{TopPin}}
\newcommand{\KS}{\operatorname{KS}}
\newcommand{\Arf}{\operatorname{arf}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\mut}{\widetilde\mu}
\newcommand{\inv}[1]{\overline{#1}}
\newcommand{\mc}[1]{\mathcal M(#1)}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Nonorientable four-manifolds with cyclic fundamental group of order two modulo four}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For every odd integer \(p>1\), we prove that the winding-\(p\) construction of Bais and Torres induces a bijection on homeomorphism classes of closed nonorientable topological four-manifolds from fundamental group \(C_2\) to \(C_{2p}\). This answers Question C of Torres and transfers the classification of Hambleton, Kreck and Teichner to \(C_{2p}\) at every Euler characteristic. The key step is to remove a specified \(S^2\times S^2\) summand from a manifold in the image. We project its hyperbolic pair to the order-two manifold and split off the projected pair there. To match the two resulting splittings we prove a relative transitivity theorem over the twisted integral group ring. The argument uses transvections at \(2\), the augmentation ideal at odd primes dividing \(p\), and a factorization on auxiliary hyperbolic planes.
\end{abstract}

\section{Introduction}

Write \(\mc{m}\) for the set of homeomorphism classes of closed, connected, nonorientable topological four-manifolds with fundamental group cyclic of order \(m\). We use the same notation for a class and its representative. The group is unmarked. Put \(H=S^2\times S^2\) and \(M_r=M\# rH\), with \(M_0=M\). Throughout, \(p>1\) is odd and may be composite.

Hambleton, Kreck and Teichner \cite[Theorems 2 and 3]{HKT} gave both a comparison theorem and a list of representatives for \(\mc{2}\). There is a simple way to change the group while retaining their invariants. In \(P\in\mc{2}\), remove an open tubular neighborhood of a locally flat loop generating \(\pi_1P\). Glue in the exterior of an embedded loop of winding number \(p\) in the nonorientable \(S^3\)-bundle over \(S^1\). Denote the result by \(P(p)\). This is the construction of Bais and Torres \cite{BT} used in Construction A of Torres \cite{Tor}. Torres proved that \(P(p)\) determines \(P\) up to homeomorphism and asked whether the invariants classify all the manifolds in \(\mc{2p}\).

\begin{theorem}\label{thm:main}
The map
\[
       \mc{2}\longrightarrow\mc{2p},\qquad [P]\longmapsto[P(p)]
\]
is a bijection. It preserves Euler characteristic and commutes with connected sum with \(H\).
\end{theorem}

Here and below the pin signs refer to the stable \emph{normal} bundle, as in \cite{HKT}. Passing to the tangent bundle interchanges the signs \cite[Lemma 1]{Tor}. The types I, II and III mean, respectively, that neither pin structure exists, that a \(\PP^+\)-structure exists, and that a \(\PP^-\)-structure exists. Write \(\mathcal A(M)\) for the set of Brown--Arf values in \((\Z/8)/\{x\sim -x\}\) of primitive \(\PP^c\)-structures, with primitivity specified in Section~\ref{sec:comparison}.

\begin{corollary}[Torres's Question C]\label{cor:question}
Two manifolds in \(\mc{2p}\) are homeomorphic if and only if they have the same type, the same three numbers
\[
             \chi(M),\qquad \langle w_1(M)^4,[M]_2\rangle,\qquad \KS(M),
\]
and their sets \(\mathcal A\) have a common element. The number of classes is given in Table~\ref{tab:number}.
\end{corollary}

\begin{table}[ht]
\centering
\caption{Homeomorphism classes for each fixed \(p\) and Euler characteristic.}
\label{tab:number}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Euler characteristic & I & II & III & Total\\
\midrule
\(1\) & 0 & 0 & 2 & 2\\
\(2\) & 4 & 2 & 4 & 10\\
Odd, at least \(3\) & 4 & 0 & 4 & 8\\
Even, at least \(4\) & 4 & 2 & 6 & 12\\
\bottomrule
\end{tabular}
\end{table}

Injectivity is the first assertion of Torres's Theorem B \cite{Tor}. We retain the pin-type condition in his Question C and in \cite[Theorem 2]{HKT}. Debray's stable classification \cite{Debray} gives twenty stable homeomorphism classes for each of the two groups. All of them are represented by the construction. Torres \cite[Remarks 9 and 10]{Tor} also records coverage after two stabilizations using Khan's cancellation theorem \cite{Khan}. The first version of \cite{Tor} posed the removal of the two summands explicitly as Conjecture G. Our contribution is surjectivity before stabilization. In particular, at \(\chi=1\) the two examples obtained from \(\RP^4\) and its star partner exhaust the possibilities.

There is an obstruction to simply cancelling the stabilization in a comparison with a fixed model. Already for \(C_2\), the manifolds
\[
       \RP^4\#\CP^2\qquad\text{and}\qquad
       ({}^{*}\RP^4)\# CH
\]
are distinct and become homeomorphic after adding \(H\) \cite[p.~651]{HKT}. Here \(CH\) is the Chern manifold. The same phenomenon persists under the construction. We instead prove the following assertion about its image.

\begin{theorem}[Removal of one summand]\label{thm:remove}
If \(N\in\mc{2p}\), \(P\in\mc{2}\) and \(N_1\cong P(p)\), there is a \(Q\in\mc{2}\) such that
\[
                         Q_1\cong P,\qquad Q(p)\cong N.
\]
\end{theorem}

\subsection*{How to choose the complement}
Transport the last hyperbolic pair of \(N_1\) to \(P(p)\). Passing to the orientation double cover and discarding torsion projects it to a hyperbolic pair on \(P\). The self-intersection condition survives this operation because the \(C_p\)-norm annihilates the kernel and the reduced target has exponent two. The hyperbolic embedding theorem of Powell, Ray and Teichner \cite[Theorem 2.3]{PRT} now gives \(P\cong Q_1\) with this prescribed pair. The new splitting induces a second pair on \(P(p)\) with the same projection.

The remaining problem is relative. On \(X_1\), with \(X=Q(p)\), we must match two pairs which agree on the rational summand where \(C_p\) acts trivially. We allow extra planes during the construction of a homeomorphism and require that it fix them on \(\pi_2\) at the end. This is enough to glue the stabilization traces to an \(s\)-cobordism. The argument follows the geometric strategy of Khan \cite{Khan}. The new algebra is the relative transitivity assertion in Theorem~\ref{thm:relative}.

The orientation-reversing involution splits the rational module into two dual halves. At \(2\) the integral lattice need not split into these halves, but the part with nontrivial \(C_p\)-action admits enough integral transvections for approximation. At odd primes the halves split. There we impose determinant one while preserving the specified pair and its dual rows. An augmentation ideal in the complement supplies the determinant correction even when \(\chi(X)=1\). Finally we turn the resulting rational map into a product of integral geometric moves. This last step uses the vanishing of \(SK_1(\Z C_{2p})\) only on a free auxiliary module.

\section{Comparison and stable coverage}\label{sec:comparison}

We recall the comparison argument to make precise the quantifier over primitive structures in Corollary~\ref{cor:question}. We then reduce the classification to Theorem~\ref{thm:remove}.

Let \(T=S^3\mathbin{\widetilde\times} S^1\), let \(\beta\) be the winding-\(p\) circle in \(T\), and let \(\alpha\) be the generating circle in \(P\). Both normal disc bundles are twisted since \(p\) is odd. Put \(U=P\setminus\operatorname{int}\nu\alpha\). Thus
\[
                     P(p)=U\cup_{\partial}(T\setminus\operatorname{int}\nu\beta).
\]
We recall why the choices of circles and gluing are immaterial. Two locally flat circles in the same free homotopy class can first be made disjoint by transversality \cite[Theorem 9.5A]{FQ}. Give disjoint disc bundles about them smooth structures and puncture the exterior at one point. Smooth the punctured exterior relative to its boundary \cite[Section 8.2]{FQ}, as in \cite[proof of Proposition 6.2]{PRT}. Thus both circles are smooth in a common punctured manifold. Puncturing preserves \(\pi_1\), and a smooth homotopy relative to the ends can be perturbed to an isotopy by parametric general position, since \(2\cdot 1+1<4\). Ambient isotopy extension with compact support and uniqueness of tubular neighborhoods \cite[Chapter 5]{FNOP} identify the exteriors. This applies to both \(\alpha\) and \(\beta\), choosing orientations of the loops as needed. By \cite[Theorems A and B]{BT} the resulting manifold is independent of the boundary gluing. We may use an identification of the disc bundles. Removing either circle preserves the fundamental group by general position. With \(a\) the class of \(\alpha\) and \(x\) a generator for \(T\), van Kampen gives
\[
              \pi_1P(p)=\langle a,x\mid a^2=1,\ x^p=a\rangle=C_{2p}.
\]
The two fillings of \(U\) have Euler characteristic zero. We can form the sum with \(H\) away from the circle.

Use the determinant character \(\pi^+\) of \cite[p.~653]{HKT}. Then \(\Arf(M,\Phi)\) is the Brown--Arf invariant of the surface obtained as a transverse inverse image of a hyperplane under a classifying map for the determinant line of \(\Phi\). The surface carries the induced normal \(\PP^+\)-structure \cite[pp.~650, 654--655]{HKT}. We take
\[
       \mathcal A(M)=\{\, [\Arf(M,\Phi)] : \Phi\text{ primitive}\,\},
       \qquad [j]=\{j,-j\}\subset\Z/8 .
\]
In types II and III use the \(\PP^c\)-structures induced by the appropriate pin structures. In type I require that evaluation of the determinant class \(c_\Phi\) map \(\pi_2 M\) onto \(\Z\), as in \cite[p.~650 and Lemma 4]{HKT}. This says that \(c_\Phi\) is primitive modulo torsion. Indeed the Hopf exact sequence gives a surjection \(\pi_2 M\to H_2(M;\Z)\) for a cyclic fundamental group, and the universal coefficient theorem identifies the free quotient of \(H^2\) with the integral dual of \(H_2\). The two pin conditions exclude each other since \(w_1^2\ne0\). The square on the classifying space restricts nontrivially to \(C_2\), and the map from group cohomology to manifold cohomology is injective in degree two.

\begin{lemma}\label{lem:trace}
The manifolds \(P\) and \(P(p)\) have the same type, \(w_1^4\)-number, Kirby--Siebenmann number and set \(\mathcal A\).
\end{lemma}
\begin{proof}
Form the circle sum bordism from \(P\sqcup T\) by joining the two closed disc bundles by \(\nu\alpha\times[0,1]\), using the disc bundle identification at the second end. Fill the incoming \(T\) with the twisted \(D^4\)-bundle over \(S^1\). The resulting bordism \(W\) from \(P\) to \(P(p)\) has one relative \(1\)-handle and one relative \(2\)-handle. Indeed, the filling of \(T\) has a \(0\)-handle and a \(1\)-handle. Cutting the base circle of the joining bundle into a \(0\)-handle and a \(1\)-handle gives a connecting \(1\)-handle and a \(2\)-handle going along the two circles in opposite directions. The connecting handle cancels the \(0\)-handle. The remaining relation is \(x^pa^{-1}\).

The relative integral chain differential is thus multiplication by \(p\), up to sign. In particular
\[
        H^2(P;\Z)\ \longleftarrow\ H^2(W;\Z)\
                        \longrightarrow\ H^2(P(p);\Z)
\]
has left arrow surjective with finite odd kernel and right arrow an isomorphism. For the latter, the dual handles have indices \(3,4\), giving injectivity with torsion-free cokernel. The ranks agree since both ends have \(b_1=b_3=b_4=0\) over \(\Q\) and equal Euler characteristic. Both restrictions in degrees one and two with \(\F_2\) coefficients are isomorphisms by the differential and duality.

The two pin obstructions are therefore preserved and the \(H^1(-;\F_2)\)-torsors of pin lifts correspond on both sides whenever they exist. A normal \(\PP^c\)-lift on \(P\) extends over \(W\), since its relative obstruction lies in \(H^3(W,P;\Z)=0\). Such lifts exist on \(P\) by \cite[p.~654]{HKT}. Their torsor group is \(H^2(-;\Z)\), so every outgoing lift also occurs. The restrictions identify the free quotients of \(H^2\) and carry the determinant class to the determinant class. This gives primitivity in both directions in type I. Bordism invariance of the Brown--Arf number \cite[Sections 2 and 3]{HKT}, allowing the boundary sign, proves the equality of sets. The remaining numbers are unoriented topological bordism invariants.
\end{proof}

\begin{proof}[Deduction of Theorem~\ref{thm:main} and Corollary~\ref{cor:question} from Theorem~\ref{thm:remove}]
Lemma~\ref{lem:trace} and the order-two comparison \cite[Theorem 2]{HKT} give injectivity, as in \cite{Tor}. Since \(P_r(p)\cong P(p)_r\), injectivity holds on stable classes as well, allowing different numbers of summands on the two sides. By \cite[Main Theorem]{Debray}, both stable sets have size twenty. The odd kernel in the orientation extension is central in each case, so the required action on its integral cohomology is trivial. Consequently every \(N\in\mc{2p}\) satisfies \(N_s\cong P(p)\) for some \(s\ge0\) and \(P\in\mc{2}\), absorbing stabilizations on the right into \(P\). Apply Theorem~\ref{thm:remove} successively \(s\) times. The same comparison now proves the criterion for all of \(\mc{2p}\).

For the count use \cite[Theorem 3]{HKT}. In type I the two bases \(\RP^4\) and \(\RP^2\times S^2\) have Euler characteristics one and two. Each has two star choices and is summed with at least one \(\CP^2\). At \(\chi=2\) there are also the two sums of \(CH\) with \(\RP^4\) or its star partner. The two type II bases are \(\RP^2\times S^2\) and its star partner, each allowing any number of \(H\)'s. In type III take the sphere bundle \(S(2\gamma\oplus\mathbb R)\) over \(\RP^2\), where \(\gamma\) is the real Hopf line, and the circle sums of one through four copies of \(\RP^4\) specified in \cite{HKT}. Their characteristics are \(2,1,2,3,4\). Each admits two star choices and any number of \(H\)'s. This gives Table~\ref{tab:number}. Finally \(\chi(M)=1+b_2(M;\Q)\ge1\) for all our manifolds.
\end{proof}

\section{Projection and geometric splitting}\label{sec:split}

Set \(G=C_2\times C_p\), with generators \(a,b\) of the indicated factors. Thus \(a\) is the unique element of order two and \(w(a)=-1,\ w(b)=1\) for the orientation character \(w\). Use
\[
 A=\Z G,\qquad \bar g=w(g)g^{-1},\qquad
 \rho:A\longrightarrow A_0=\Z C_2,\quad b\longmapsto 1 .
\]
For \(Y\) with group \(G\) write \(E_Y=\pi_2Y=H_2(\widetilde Y;\Z)\), a left \(A\)-module. The same notation with \(A_0\) applies to the order-two case. Choose a basepoint, a lift and a local orientation. We use the equivariant intersection pairing \(\lambda\) linear in the first variable, so that
\[
      \lambda(rx,sy)=r\lambda(x,y)\bar s,\qquad
      \lambda(y,x)=\inv{\lambda(x,y)} .
\]
Use the ordinary left deck action. In terms of the intersection form of the oriented universal cover, the coefficient of \(g\) is
\[
                   (g^{-1}x)\cdot y=w(g)\,(x\cdot gy).
\]
Indeed replacing \(x\) by \(rx\) for \(r\in G\) reads off the old coefficient of \(r^{-1}g\), and replacing \(y\) by \(ry\) reads off \(w(r)\) times the old coefficient of \(gr\). The universal cover is closed and simply connected. Its second homology is free abelian and its integral form unimodular. Accordingly \(\lambda\) is nonsingular over the group ring. In fact, taking the identity coefficient identifies the group-ring dual with the integral dual, with inverse \(\phi\mapsto (x\mapsto\sum_g\phi(g^{-1}x)g)\).

Write \(\Lambda_A=\{r-\bar r:r\in A\}\) as an additive subgroup. For a double point with lifted sheets meeting after translating the first sheet by \(g^{-1}\), use label \(g\) with the sign of that intersection. Interchanging sheets gives the relation \(g\sim w(g)g^{-1}\). Wall's reduced self-intersection \(\mut\) takes values in \(A/(\Lambda_A+\Z\cdot1)\) \cite[Section 1]{PRT}. It satisfies
\[
          \mut(x+y)=\mut(x)+\mut(y)+[\lambda(x,y)] .
\]
On the framed submodule \(\ker(w_2:\pi_2Y\to\F_2)\), the refinement \(\mu\) takes values in \(A/\Lambda_A\). Restoring the identity coefficient by the equation \(h+\bar h=\lambda(z,z)\) for \(h\) representing \(\mu(z)\) defines it uniquely. Indeed the omitted coefficient of the diagonal is even exactly on this submodule. The sum law holds there for \(\mu\) and \(\mu(rz)=r\mu(z)\bar r\). An ordered hyperbolic pair \((u,v)\) has mutual pairing one, zero diagonals and zero reduced self-intersections. In particular both classes are framed and \(\mu(u)=\mu(v)=0\).

\begin{lemma}\label{lem:projection}
There is a \(\rho\)-linear surjection \(d:E_{P(p)}\to E_P\) with
\[
 \lambda(dx,dy)=\rho\lambda(x,y),\qquad \mut(dx)=\rho\mut(x).
\]
It agrees on spheres in the common exterior \(U\) with filling back into \(P\). Rationally it identifies the \(C_p\)-trivial summand with \(E_P\otimes\Q\) and vanishes on the other summands.
\end{lemma}
\begin{proof}
Let \(V\) be the orientation double cover of \(P(p)\), and \(U'\) the common orientation cover of \(U\) in \(V\) and \(\widetilde P\). Since \(\pi_1V=C_p\) and \(H_2(C_p;\Z)=0\), the Hopf sequence gives a surjection
\[
               (E_{P(p)})_{C_p}\longrightarrow H_2(V;\Z)
\]
with finite kernel by rational transfer. Both \(V\) and \(\widetilde P\) have second Betti number \(2\chi(P)-2\). The complement of the lifted circle in \(\widetilde P\) retracts to \(U'\), so by general position every class of \(H_2(\widetilde P;\Z)\) is represented by a sphere in \(U'\).

Choose such representatives of a basis. Their ordinary intersection matrix in \(V\) is unchanged. Since it is unimodular and of full rank, they give a basis of \(H_2(V;\Z)/\mathrm{torsion}\). Pairing with the chosen spheres shows that the resulting identification with \(H_2(\widetilde P;\Z)\) respects every cycle in \(U'\), hence also the deck involution. This defines \(d\). In the orientation cover, intersecting the projected cycles with one translated by the inverse of a deck element sums the intersections over all lifts of that element. The sign \(w\) is constant on each coset of \(C_p\). Thus the two coefficients downstairs are the two coset sums, proving the assertion for \(\lambda\).

Use compatible local orientations on the two fillings. For spheres in \(U\), the double-point labels project under \(\rho\) by their definition. It suffices to prove that \(\rho\mut\) vanishes on \(\ker d\), since all cross terms with this kernel project to zero. Its restriction to the kernel is additive, with values in \(\Z/2\) generated by the class of \(a\). For \(z\in\ker d\) the norm \((1+b+\cdots+b^{p-1})z\) vanishes rationally, hence integrally. Thus \(pz\in(b-1)E_{P(p)}\). Now \(\rho\mut(by)=\rho\mut(y)\) and \(\mut(-y)=\mut(y)\). In the sum formula for \(by-y\) the projected cross term is \(-\rho\lambda(y,y)\), which is zero in the reduced quotient since a hermitian element of \(A_0\) has zero \(a\)-coefficient. This proves the vanishing on \((b-1)E_{P(p)}\), and oddness of \(p\) gives it on the whole kernel.
\end{proof}

Set \(\epsilon=p^{-1}\sum_{j=0}^{p-1}b^j\in\Q G\). Write \(\HH(A)\) for the standard hyperbolic plane, with mutual pairing one and zero quadratic values on its basis. Call an \(A\)-linear isometry of \(\pi_2Y\) \emph{stably realized} if a self-homeomorphism of some \(Y_r\) induces the given map direct summed with the identity on the \(r\) extra hyperbolic planes, with the chosen group identification. We take the realization with a fixed based ball, so products and inverses are allowed by passing to a common stabilization.

\begin{theorem}[Relative transitivity]\label{thm:relative}
Let \(X\in\mc{2p}\) and \(D=E_X\perp\HH(A)=\pi_2 X_1\), with standard pair \(e,f\) in the displayed plane. If \(u,v\) form an ordered hyperbolic pair in \(D\) with
\[
                         \epsilon u=\epsilon e,\qquad
                         \epsilon v=\epsilon f,
\]
then a stably realized isometry takes \(e,f\) to \(u,v\).
\end{theorem}

We give the proof in Sections~\ref{sec:moves}--\ref{sec:factor}. First we finish the topology.

\begin{proof}[Proof of Theorem~\ref{thm:remove} assuming Theorem~\ref{thm:relative}]
Let \(F:N_1\to P(p)\) be the given homeomorphism, and write \(u,v\) for the images of the last standard pair, with compatible base data. The projection \(du,dv\) is hyperbolic by Lemma~\ref{lem:projection}. The hyperbolic embedding theorem \cite[Theorem 2.3]{PRT} applies since \(C_2\) is good. It splits \(P\) as \(Q_1\) with \(du,dv\) the prescribed standard classes. In particular \(Q\) is nonorientable with group \(C_2\).

Make the two transverse core spheres disjoint from \(\alpha\) by a small ambient isotopy, using topological transversality \cite[Section 9.5]{FQ}. We can shrink the tube of \(\alpha\) and the plumbed neighborhood of the cores so that they are disjoint. The latter is a punctured \(H\). Removing it and capping leaves \(Q\) with the generating loop still present. Thus replacing the tube gives a splitting \(P(p)=X_1\), where \(X=Q(p)\). Choose the whisker to the plumbing in the common exterior, which surjects on the fundamental group of \(P\), and transport orientations along it. By Lemma~\ref{lem:projection} the standard pair \(e,f\) in this splitting has \(de=du,\ df=dv\). Changes of the marking of \(G\) preserve \(a\) and \(C_p\). The rational assertion of that lemma yields precisely the two equalities of Theorem~\ref{thm:relative}.

Apply that theorem and compose with the stabilized inverse of \(F\). We obtain a homeomorphism \(X_r\to N_r\), \(r\ge1\), matching all \(r\) added pairs on \(\pi_2\). Glue the stabilization traces along it, as in \cite[Lemma 2.13]{Khan}. Explicitly, from \(X\) attach \(r\) five-dimensional \(2\)-handles on trivial circles in balls with the framings giving \(H\). Use the reverse construction toward \(N\). Choose the first spheres as belts on the \(X\) side and the second as belts on the \(N\) side, interchanging the two factors of \(H\) where needed. The resulting \(3\)-handle attaching spheres pair with the \(2\)-handle belts by the identity matrix over \(A\), up to choices of signs and lifts. Both ends induce isomorphisms on fundamental groups. In either direction the relative universal chain complex has just the two handle groups with this invertible, torsion-zero differential. Hence we have an \(s\)-cobordism. Its group is finite and therefore good, so the five-dimensional topological \(s\)-cobordism theorem \cite[Section 7.1]{FQ} gives \(X\cong N\).
\end{proof}

\section{Geometric moves and the module}\label{sec:moves}

Write \(E=E_X\) and \(c=\chi(X)\ge1\). We first record exactly which moves we will use, including their action on the full lattice when \(w_2\) is nonzero.

\begin{lemma}\label{lem:moves}
For \(z\in E\) framed and \(h\in A\) representing \(\mu(z)\), the map
\begin{equation}\label{eq:move}
 T_e(z,h):\quad e\longmapsto e,\quad f\longmapsto f+z-he,\quad
 y\longmapsto y-\lambda(y,z)e\quad(y\in E)
\end{equation}
is stably realized. The same holds for \(T_f\) with \(e,f\) interchanged and for hyperbolizations of elementary matrices on free summands of standard planes.
\end{lemma}

\begin{proof}
These are the transvections of \cite[Lemmas 2.8 and 2.11]{Khan}. We include a realization in our left-module convention. The identity \(h+\bar h=\lambda(z,z)\) verifies the isometry, and multiplication gives
\[
 T_e(z,h)T_e(z',h')=T_e(z+z',h+h'+\lambda(z',z)).
\]
First suppose \(z\) is the first member of a hyperbolic pair \(z,z^*\) in the complement and \(h=0\). Split off this pair in the complement by \cite[Theorem 2.3]{PRT}. The two punctured copies of \(H\), joined along an arc, form a punctured \(H\# H\). Choose the arc in the class prescribed by the two whiskers, so that the chosen lifts lie in a single lift of this simply connected piece. On it the integral isometry
\[
                  f\mapsto f+z,\qquad z^*\mapsto z^*-e
\]
fixes \(e,z\). It is induced by a homeomorphism by \cite[Section 10.1]{FQ}, taken fixed on a ball by the annulus theorem and isotopy of orientation-preserving self-homeomorphisms of \(S^3\) to the identity. Extending over the exterior by the identity realizes \eqref{eq:move} on every translate. The connected sum decomposition on the universal cover identifies the exterior contribution with the orthogonal complement of these two planes. The support can avoid a based ball.

For general \(z,h\), use Khan's decomposition with an auxiliary pair \(r,s\). Apply the zero-parameter transvections in the order listed, starting with the leftmost vector
\[
                         z+r-hs,\qquad -r,\qquad hs .
\]
Since \(\mu(r-hs)=[-h]\), the first two vectors have zero quadratic value and have respective hyperbolic partners \(s,-s\). For the third, apply first the move for \(t+hs\) and then the move for \(-t\), using a further auxiliary pair \(t,t^*\). Their partners are \(t^*,-t^*\). Indeed \(hs\) is isotropic and orthogonal to \(t\). The multiplication law gives total vector \(z\) and total parameter \(h\), since \(\lambda(z+r-hs,-r)=h\) and \(\lambda(z-hs,hs)=0\). The product fixes the extra pairs. Finally a shear \(e_i\mapsto e_i+q e_j\), \(i\ne j\), with inverse adjoint on the dual basis, is \(T_{f_i}(q e_j,0)\).
\end{proof}

\subsection{The rational halves}

Write \(D^\pm=\{y\in D:ay=\pm y\}\) and \(y^\pm=(1\pm a)y/2\) over \(\Q\). We use subscripts \(\Q\) and \(\ell\) for tensoring lattices with \(\Q\) and with the \(\ell\)-adic integers \(\Z_\ell\), respectively. Since \(\bar a=-a\), each half is totally isotropic and the two halves pair perfectly over \(\Q\). Identify the plus algebra with
\[
                   R_{\Q}=\Q[C_p]=\prod_{d\mid p}\Q(\zeta_d)
\]
by evaluation at \(a=1\). The adjoint uses \(b\mapsto b^{-1}\) between the two halves. On each factor of \(R_\Q\) the dimensions of \(E_\Q^+\) and \(E_\Q^-\) are
\begin{equation}\label{eq:ranks}
                   c-1\ \text{if }d=1,\qquad c\ \text{if }d>1 .
\end{equation}
Indeed take the universal chains of a finite four-dimensional CW model for \(X\) \cite[Theorem 3.16]{FNOP}. The homology in degrees zero and four is the trivial and orientation module, respectively, and degrees one and three vanish. Thus the rational representation class is
\[
               [E_\Q]=c[\Q G]-[\Q]-[\Q^w].
\]

A plus automorphism \(g\) extends uniquely to an isometry by inverse adjoint on the minus half. We specify its effect on a pair by columns and rows. Order the plus coordinates as \(E_\Q^+,e^+,f^+\). For the target pair \(u,v\) define
\begin{equation}\label{eq:frame}
 C=(u^+\ \ v^+),\qquad
 L(y)=\binom{\lambda(y,v^-)}{\lambda(y,u^-)}
 \quad(y\in D^+_\Q).
\end{equation}
Here values are read in the plus algebra. The pair equations give \(LC=1_2\). For the standard pair denote these maps by \(C_*,L_*\), the inclusion and projection of the last two coordinates. The isometric extension of \(g\) takes \(e,f\) to \(u,v\) precisely when
\begin{equation}\label{eq:conditions}
                    gC_*=C,\qquad Lg=L_* .
\end{equation}
The second equation prescribes both minus components by nonsingularity. Under the hypothesis of Theorem~\ref{thm:relative}, \(C,L\) are standard on \(d=1\).

\subsection{Integral structure at a prime}

The following elementary description of the local modules will also explain why an odd prime dividing the group order requires special treatment.

\begin{lemma}\label{lem:modules}
At \(2\), on each local factor of \((1-\epsilon)A_2\), the corresponding part of \(E_2\) is free of rank \(c\).

At an odd prime \(\ell\) write \(p=\ell^s m\), \(\ell\nmid m\). On the plus half, the coefficient ring \(R_\ell=\Z_\ell[C_p]\) splits by the factors of \(\Z_\ell[C_m]\). On each nontrivial factor of the latter, \(E_\ell^+\) is free of rank \(c\) over the corresponding factor of \(R_\ell\). On the trivial factor it is
\begin{equation}\label{eq:ideal}
           (R')^{c-1}\oplus I,\qquad
           R'=\Z_\ell[C_{\ell^s}],\quad I=(t-1)R',
\end{equation}
where \(t\) generates \(C_{\ell^s}\).
\end{lemma}

\begin{proof}
The factors of \(\Z_\ell[C_m]\) are unramified integer rings \(\mathcal O\), by separability modulo \(\ell\) and Hensel lifting. Adjoining \(C_{\ell^s}\) gives local rings \(\mathcal O[C_{\ell^s}]\), since their reductions have nilpotent augmentation ideal and residue field \(\mathcal O/\ell\). The same discussion at \(2\) gives \(\mathcal O[C_2]\) by first splitting \(\Z_2[C_p]\). At odd \(\ell\) the idempotents \((1\pm a)/2\) split integrally.

Project the universal chain complex to one of the indicated local factors. On all of these \(H_4=H_3=0\). The image of the top differential is a free summand of the degree-three term. Indeed projective group-ring lattices are injective for lattice exact sequences, since the group ring is coinduced from \(\Z_\ell\) and the sequences split over \(\Z_\ell\). This applies to each direct factor. The quotient in degree three is then projective and splits off degree two in the same way. These are lattice sequences since the homology is torsion-free over \(\Z_\ell\). The remaining projectives are free over the local factor. If \(H_0=0\), splitting from the bottom now makes the middle homology free of rank \(c\) by \eqref{eq:ranks}.

Only the block in \eqref{eq:ideal} has \(H_0\ne0\). We are left with an exact sequence of \(R'\)-modules
\[
       0\longrightarrow E_\ell^+|_{R'}\longrightarrow F_2
       \longrightarrow F_1\longrightarrow F_0
       \longrightarrow\Z_\ell\longrightarrow0
\]
with the \(F_i\) free. For \(s=0\) this splits and \(I=0\). For \(s>0\), choose a basis of \(F_0\) giving the augmentation on one coordinate and zero on the rest. The latter coordinates split off with matching summands of \(F_1\). The remaining \(F_1\) surjects onto \(I\). Choose a coordinate mapping to \(t-1\) and clear all other images, splitting off these coordinates against \(F_2\). This is possible because a lift of the generator of a nonzero cyclic module over a local ring is unimodular. The remaining \(F_2\) maps onto the norm ideal, the kernel of multiplication by \(t-1\). Again use one coordinate for the norm and clear the others. The norm has kernel \(I\), giving \eqref{eq:ideal} with free multiplicity determined by \eqref{eq:ranks}.
\end{proof}

\section{Approximation at two}\label{sec:two}

For the rest of the proof let \(u,v\) satisfy Theorem~\ref{thm:relative}. The idempotent \(\epsilon\) belongs to \(A_2\). Put \(B=(1-\epsilon)A_2\). Although the two eigenspaces of \(a\) need not split the integral module here, the involution on \(B\) has a useful trace property.

\begin{lemma}\label{lem:two}
For any \(n\ge1\) a product of the moves of Lemma~\ref{lem:moves} on \(D\), acting trivially on \(\epsilon D_\Q\), carries \(u,v\) to a pair congruent to \(e,f\) modulo \(2^nD_2\).
\end{lemma}
\begin{proof}
On \(B\) we first work locally with the formulas \eqref{eq:move} and their \(f\)-versions, allowing all parameters with \(h+\bar h=\lambda(z,z)\). We will show transitivity for these formulas and then approximate their parameters by global ones.

Inversion of \(b\) permutes the nontrivial unramified factors of \(\Z_2[C_p]\). Each orbit consists of two exchanged factors or one factor with nontrivial residue involution, since a nonidentity root of odd order differs from its inverse. Adjoining \(a\) gives local rings \(S=\mathcal O[C_2]\) with maximal ideal \(\mathfrak m=(2,a-1)\). On each orbit there is a \(\tau\) with \(\tau+\bar\tau=1\). For an exchanged pair take the first idempotent. For a fixed factor lift an element of nonzero field trace and divide by its trace. In particular each skew element \(q\) equals \(\tau q-\inv{\tau q}\). By Lemma~\ref{lem:modules} the complement is free of rank \(c\ge1\) on each factor.

\smallskip
\noindent\emph{Exchanged factors.}
An isometry is a linear automorphism on one factor and the inverse adjoint on the other. In the first factor the moves give elementary matrices between \(e,f\) and each coordinate of the complement. Indeed choosing \(z\) supported on the first factor adds an arbitrary column to the complement from a plane coordinate, and using only the second factor supplies an arbitrary row by duality. In either case \(h=0\) is allowed. Taking \(z=0\) and a skew \(h\) gives all shears between \(e,f\). Commutators give the other elementary matrices. The target pair prescribes a split two-frame with dual rows as in \eqref{eq:conditions}, now for the exchanged factors. Choose a basis of the common kernel of the rows and normalize the determinant on one of its \(c\) basis vectors. The resulting determinant-one matrix is elementary by elimination over a local ring. This proves transitivity on this orbit.

\smallskip
\noindent\emph{A fixed factor.}
Let \(k\) be its residue field and \(k_0\) the fixed field. Every fixed unit of \(S\) is a norm of a unit. Solve first by the norm map of finite fields. If the remaining ratio is \(1+y\) with \(y=\bar y\in\mathfrak m^j\), the norm of \(1+\tau y\) is \(1+y\) modulo \(\mathfrak m^{j+1}\). Completeness gives the lift. The nonsingular residue hermitian form of the complement represents a nonzero value. Otherwise polarization with arbitrary scalars in \(k\) would force the trace pairing with every entry to vanish, contradicting nonsingularity. Lifting this vector and scaling by the norm argument shows that the complement represents every fixed unit of \(S\).

Write the first member of the pair as \(s e+t f+z\). Make \(t\) a unit if needed. If \(s\) is a unit use \(T_f(0,h)\) for a skew unit \(h\), obtained by subtracting conjugates of a lift from outside \(k_0\). If both coefficients are nonunits, primitivity implies that \(z\) pairs to a unit with some vector \(z'\) of the complement. Then \(T_f(z',h)\) makes the \(f\)-coefficient a unit, with \(h=\tau\lambda(z',z')\). Next \(T_e(-t^{-1}z,h')\) with the required trace clears the complement. The remaining \(e\)-coefficient divided by \(t\) is skew by isotropy and can be cleared by \(T_e(0,h'')\), leaving \(tf\).

For any unit \(h\) whose trace is a unit choose \(z'\) with \(\lambda(z',z')=h+\bar h\). Applying \(T_e(z',h)\) to \(tf\) gives \(e\)-coefficient \(-th\). Clearing the other components with \(T_f\) as above leaves \((-th)e\). The reverse transition uses \(T_f\) first. Products of two such multipliers give every unit. Indeed allowed residues are exactly \(k^\times\setminus k_0^\times\), and for a prescribed unit of residue \(d\) we may choose the first residue outside \(k_0^\times\cup d k_0^\times\), as the index is \(|k_0|+1\ge3\). Divide to get the second multiplier. Thus one transition followed by two more takes \(tf\) to \(e\). Once the first member is \(e\), the second is \(f+z''-h'e\) with \(h'+\bar h'=\lambda(z'',z'')\), and a final inverse transvection finishes.

\smallskip
\noindent\emph{Global approximation.}
Put \(E^\circ=\ker(\epsilon:E\to E_\Q)\). Its completion at \(2\) is \((1-\epsilon)E_2\), by taking the kernel of the integral norm map. For \(z\in E^\circ\) one has \(pz\in(b-1)E\). Hence \(w_2(z)=0\) by invariance and oddness of \(p\). Also \(\rho\lambda(z,E)=0\), and the last paragraph of the proof of Lemma~\ref{lem:projection} gives \(\rho\mut(z)=0\) using just these norm and pairing properties. The diagonal equation gives \(\rho\mu(z)=0\). We may therefore choose an integral representative \(h_0\) of \(\mu(z)\) with \(\rho h_0=0\) by subtracting a lift of a difference \(r-\bar r\).

For a desired local vector and parameter \(z_B,h_B\), choose \(z\in E^\circ\) arbitrarily close to \(z_B\). Then
\[
            \Delta=\lambda(z_B,z_B)-\lambda(z,z)
\]
is small in \(B\), and \(h_B-h_0-\tau\Delta\) is skew in \(B\). Write it as a difference and approximate the element defining that difference by an element of \(\ker(\rho:A\to A_0)\), dense in \(B\). Adding the resulting integral difference to \(h_0\) approximates \(h_B\) and leaves \(\mu(z)\) unchanged. This treats all orbits at once, with zero parameters on unused orbits. All these moves fix the trivial block. Approximate the finitely many moves of a local word taking the pair to standard and use continuity of their product.
\end{proof}

\section{An integral condition on a rational isometry}\label{sec:integral}

We now choose the required map on the plus half. Our integral condition is designed to give the geometric factorization in Section~\ref{sec:factor}. Define an additive lattice in \(\End_{R_\Q}(D^+_\Q)\) by
\begin{equation}\label{eq:lattice}
  \JJ=\left\langle y\longmapsto \lambda(y,w)v
       \ \middle|\ v\in 2D^+,\ w\in 2D^- \right\rangle_{\Z}.
\end{equation}
Each displayed operator, extended by zero on the minus half, maps \(D\) to \(D\). Indeed \(\lambda(y,w)\) for \(y\in D\) lies in \(A\) and is supported on the rational plus half, and \(\lambda(y^-,w)=0\). The doubles in \eqref{eq:lattice} are framed with zero quadratic value. For instance if \(v_0\in D^+\), then \(\lambda(v_0,v_0)=0\), so \(v_0\) is framed and \(\mu(v_0)\) is represented by a skew element. Twice any such element lies in \(\Lambda_A\). Hence \(\mu(2v_0)=0\), and likewise on the minus side.

Rational duality makes \(\JJ\) a full lattice, since the operators span all rank-one maps on each field factor and their sums span all endomorphisms. Thus \(\JJ_2\) contains an open neighborhood of zero. When \(\ell\) is odd the idempotents \((1\pm a)/2\) are integral and the minus half represents the full \(R_\ell\)-dual of the plus half via \(\lambda\). It follows that
\begin{equation}\label{eq:factor-ideal}
 \JJ_\ell=\{\,T\in\End_{R_\ell}(D_\ell^+):
       T\text{ factors through a finite free }R_\ell\text{-module}\,\}.
\end{equation}
Indeed these maps are exactly finite sums of columns times linear functionals. In particular the right hand side is a two-sided ideal.

\begin{proposition}\label{prop:g}
After applying a product as in Lemma~\ref{lem:two} to the target pair, there exists an \(R_\Q\)-linear automorphism \(g\) of \(D_\Q^+\) satisfying \eqref{eq:conditions} such that
\[
                 \epsilon g=\epsilon,\qquad
                 \det g=1\ \text{on each field factor},\qquad
                 g-1\in\JJ .
\]
\end{proposition}

\begin{proof}
We construct local solutions and then approximate in the group that stabilizes both columns and rows. In each step use the identity at the rational trivial character of \(C_p\).

\smallskip
\noindent\emph{At two.}
Over each nontrivial field factor after extension to \(\Q_2\), use \(C\) for the last two columns and project the old complementary basis by \(1-CL\) to \(\ker L\). For a pair sufficiently close to the standard pair the result is a basis. Multiply the first complementary column by the inverse determinant, possible since \(c\ge1\). This construction is continuous near the standard frame and gives the identity at that frame. Thus after a sufficiently close approximation in Lemma~\ref{lem:two}, the local solution \(g_2\) has \(g_2-1\in\JJ_2\). Fix this modified pair for the rest of the proof.

\smallskip
\noindent\emph{At an odd prime \(\ell\).}
The maps \(C,L\) are integral here. Use the notation and decomposition of Lemma~\ref{lem:modules}. On each nontrivial \(C_m\)-factor the complement is free of rank \(c\) over a local ring. The columns split off by \(L\), and \(\ker L\) is a free complement. Choose a basis there and adjust one column to get determinant one. On this factor \eqref{eq:factor-ideal} imposes no further condition.

On the trivial \(C_m\)-factor there is nothing left to do for \(s=0\). Suppose \(s>0\) and write \(K=(R')^{c-1}\oplus I\). In the decomposition \(K\oplus (R')^2\) write
\[
                 C=\binom{B_0}{D_0},\qquad L=(U_0,\ V),
                 \qquad U_0B_0+VD_0=1_2 .
\]
Here \(V,D_0\) have augmentation \(1_2\) by the rational trivial-character condition. In particular \(V\) is invertible over \(R'\), whose maximal ideal is \((\ell,t-1)\). Consider
\[
            g_0=\begin{pmatrix}
                  1&B_0\\ -V^{-1}U_0&D_0
                \end{pmatrix}.
\]
It has last columns \(C\) and \(Lg_0=L_*\). Elimination of the lower left block leaves Schur complement
\[
                     D_0+V^{-1}U_0B_0=V^{-1}.
\]
Thus \(g_0\) is an automorphism, with determinant \((\det V)^{-1}\) on every rational component. It is the identity at the trivial character since there \(B_0,U_0\) are zero. Every nonzero block of \(g_0-1\) has free source or free target, so the difference factors through a free module.

Precompose \(g_0\) with multiplication by \(\det V\) on \(I\), leaving the other summands fixed. This preserves both equations \eqref{eq:conditions}. The difference of the precomposing map from the identity on \(I\) factors as
\[
               I\lhook\joinrel\longrightarrow R'
                  \xrightarrow{\ \det V-1\ } I
\]
because \(\det V\) has augmentation one. On every nontrivial rational factor of \(C_{\ell^s}\), the ideal \(I\) has rank one. Hence the determinant is now one, and the difference from the identity still factors through a free module. This is why the construction works even for \(K=I\). Combining the factors gives \(g_\ell-1\in\JJ_\ell\).

\smallskip
\noindent\emph{Simultaneous choice.}
First choose a rational solution \(g_{\Q}\) of the frame and determinant equations, with the prescribed trivial component, by completing the columns with a basis of the row kernel and adjusting the determinant. Two such solutions differ on the right by a map fixing \(C_*,L_*\), hence by an element of
\[
                     \prod_{d\mid p,\ d>1}\SL_c(\Q(\zeta_d))
\]
on the standard complements. This description holds after any completion as well. When \(c=1\) the group is trivial, so \(g_{\Q}\) is already the local solution everywhere.

For \(c\ge2\) use strong approximation for special linear groups away from the archimedean places (see \cite{Rap}). Here is the elementary argument in the form needed. Fix bases of the complements over the cyclotomic fields. Outside a finite set of rational primes containing \(2\) and the divisors of \(p\), the lattice \(\JJ\) in these full matrix coordinates is the product of the integral matrix lattices and \(g_{\Q}\) is integral. This follows by commensurability of full lattices. Enlarge the set if necessary for the chosen bases. At primes in the set approximate \(g_{\Q}^{-1}g_\ell\) by a single element of the displayed group integral elsewhere. Indeed each local matrix is a product of elementary matrices over its field. Concatenate the words for all places, inserting zero parameters in the other places for each word. Approximate each parameter simultaneously in a given number field by an element of its integer ring with the primes in the set inverted. This follows by clearing denominators with a rational integer supported on the set and applying the Chinese remainder theorem at the finitely many prime ideals.

Right multiplication by this approximation gives \(g\). Membership of \(g-1\) in \(\JJ_\ell\) is open at the selected primes and holds by integrality elsewhere. A rational point lying in every completion of a lattice belongs to that lattice. This proves the proposition.
\end{proof}

\section{Realizing the correction}\label{sec:factor}

The congruence \(g-1\in\JJ\) lets us use a free module to realize \(g\), even though the integral eigenspaces need not split \(D\). We keep track of the two halves of each auxiliary plane separately.

\begin{proof}[Proof of Theorem~\ref{thm:relative}]
Use Proposition~\ref{prop:g}, retaining the modified target pair for now. Extend \(g\) temporarily by the identity on \(D_\Q^-\). By \eqref{eq:lattice} this endomorphism of \(D_\Q\) has the form \(1+FJ\), with integral maps
\[
 \begin{aligned}
 F:B_1=A^k&\longrightarrow D, & F(l)&=\sum_i l_i v_i,& v_i&\in 2D^+,\\
 J:D&\longrightarrow B_1, & J(y)_i&=\lambda(y,w_i),& w_i&\in 2D^-.
 \end{aligned}
\]
Thus \(F\) and \(J\) vanish on minus inputs and take values in the plus half. Set \(h=1+JF\) on \(B_1\). Over each field factor of \(\Q G\) the rectangular determinant identity gives
\[
                     \det(1+JF)=\det(1+FJ)=1 .
\]
Since \(A\) is commutative and injects into \(\Q G\), \(h\) has determinant one in \(A\) and is invertible there. By Bass, Milnor and Serre \cite[Corollary 4.11, (4.12) and Proposition 4.14]{BMS}, \(SK_1(A)=0\). Indeed their finiteness argument for finite abelian groups and the absence of \(\ell\)-torsion when the \(\ell\)-primary part is cyclic apply for every \(\ell\). Consequently \(h\) becomes elementary upon adding identity coordinates.

Add \(\HH(B_1)=B_1\oplus B_1^*\) with standard pairs \(e_i,f_i\), the \(e_i\) spanning \(B_1\). In the rational space consider
\[
             D_\Q^+\oplus B_{1,\Q}^+
        \quad\text{paired with}\quad D_\Q^-\oplus(B_1^*)_\Q^- .
\]
On the first space form the shears
\[
           X(F)=\begin{pmatrix}1&F\\0&1\end{pmatrix},
           \qquad
           Y(J)=\begin{pmatrix}1&0\\J&1\end{pmatrix}.
\]
Extend them by inverse adjoint on the second space and by the identity on \(B_{1,\Q}^-\oplus(B_1^*)_\Q^+\).

These extensions are integral and stably realized. Specifically, \(X(F)\) is the product of \(T_{f_i}(v_i,0)\). It adds \(v_i\) to \(e_i\) and acts on \(D\) by subtracting \(\sum_i\lambda(y,v_i)f_i\). Similarly \(Y(J)\) is the product of \(T_{e_i}(-w_i,0)\), adding \(J(y)\) to \(y\in D\) and subtracting \(w_i\) from \(f_i\). The vectors within each family are mutually orthogonal with zero quadratic value. The same argument applies to \(X(-Fh^{-1})\) and \(Y(-h^{-1}J)\). The new columns are integral linear combinations of the \(v_i\), and the new rows are represented by combinations of the \(w_i\) with conjugated coefficients. They remain in the doubled eigenspaces.

On the first space multiply to obtain
\begin{equation}\label{eq:four}
 X(-Fh^{-1})\,Y(J)\,X(F)\,Y(-h^{-1}J)
    =\begin{pmatrix}(1+FJ)^{-1}&0\\0&h\end{pmatrix}.
\end{equation}
Indeed the last three factors have bottom row \((0,h)\) and top row \((1-Fh^{-1}J,F)\). On the paired space the product has the inverse adjoint action. As \(h\) is already the identity on \(B_{1,\Q}^-\), the entire action on the auxiliary planes is the hyperbolization of \(h\). Cancel this action by the hyperbolization of a stabilized elementary factorization of \(h^{-1}\), using Lemma~\ref{lem:moves}. Any new coordinates for this factorization are fixed in the product. Take the inverse of the resulting word.

We have obtained the isometry with plus map \(g\) and minus map its inverse adjoint, fixing all added pairs. The calculation over \(\Q\) determines the full integral action because the underlying abelian groups are torsion-free. By \eqref{eq:conditions} it takes \(e,f\) to the modified pair. Undoing the moves of Lemma~\ref{lem:two} completes the proof.
\end{proof}

\end{document}